\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor}
\usepackage[hidelinks]{hyperref}
\definecolor{ink}{RGB}{12,85,90}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\spred}{\operatorname{spread}}
\newcommand{\E}{\mathbb E}
\newcommand{\hd}[1]{\section[#1]{\color{ink}#1}}
\hypersetup{pdftitle={How many edges preserve the Lipschitz spread of a complete graph?},pdfauthor={Atsuo Sadahiro},pdfkeywords={graph spread, Lipschitz functions, extremal graph theory, sensitivity analysis}}
\begin{document}
\thispagestyle{empty}
\noindent{\color{ink}\small Q-SPACE \quad / \quad THE GEOMETRY OF OBSERVABILITY \hfill 29 DECEMBER 2026}
\par\noindent{\color{ink}\rule{\linewidth}{1pt}}
\begin{center}
{\LARGE\bfseries How many edges preserve the Lipschitz spread\\[4pt] of a complete graph?}\\[13pt]
{\large Atsuo Sadahiro}\\[3pt]
{\small ORCID 0009-0007-0245-0426 \quad$\cdot$\quad v1.0.0 \quad$\cdot$\quad CC BY 4.0}
\end{center}
\begin{abstract}
The spread of a graph is the largest variance of a real function whose values differ by at most one across each edge, with vertices sampled uniformly. We determine the fewest edges that retain the spread of the complete graph for every order $n\ge 3$. The minimum is $n^2/4+n^{3/2}/\sqrt{2}+O(n)$, so the required fraction of all pairs approaches one half. The exact formula comes from a sharp bound on the number of edges that can be omitted at a single vertex. We attain the bound using checkable certificates for $n<4096$ and random circulant graphs for larger orders. We also determine how many pairwise comparisons preserve the worst-case displacement bound for a perturbed simplex minimum. As the allowed slope of the error differences grows, this count drops at most twice. The smallest order with two drops is 781.
\end{abstract}
\hd{The question}
Fourteen quantities admit 91 unordered comparisons (Figure 1, page 6). Suppose we retain 70, with each quantity compared to ten others. One choice preserves the full sensitivity bound over a range of error slopes. Another choice with exactly the same degrees fails throughout the admissible range. What distinguishes the two designs?

The answer depends on which groups can avoid comparison with each other. Two such groups support the extreme values of a potential. The other vertices can occupy at most two further levels in a worst case. A single vertex facing an unobserved group bounds the number of comparisons one can omit at that vertex. The main step is to realize this local bound simultaneously across the graph.

\paragraph{Context.}
We use spread in the sense of Alon, Boppana and Spencer \cite{abs}. Addario-Berry, Janson and McDiarmid \cite{spread} give an average-degree obstruction and show that, for fixed $\epsilon>0$, sufficiently large fixed degree yields spread below $1/4+\epsilon$ with high probability in random regular graphs. Farhadi et al.\ \cite{mve} place spread within maximum variance embedding. Here the target is exact equality at fixed order. We also allow a relative slope, which changes the metric and the target together. Our count concerns uniform comparisons of functions. It does not count samples required to estimate them.

\paragraph{A distinction in scale.}
At zero relative slope, any fixed positive tolerance above $1/4$ thus allows a linear edge budget for large orders. Exact equality with the complete graph requires a quadratic budget. For even $n\ge12$ the maximum number of omitted edges is $n\lfloor n/2+1-\sqrt{2n}\rfloor/2$.

\newpage
\hd{Model and exact count}
Write $V=\{1,\ldots,n\}$, $n\ge3$, and $H=\{x\in\R^n:\sum_i x_i=0\}$ with Euclidean norm. For bounded errors $e_i:H\to\R$ let
\[
 F_e(x)=\max_i(x_i+e_i(x)),\quad
 \Lip(e_i)\le L,\quad \Lip(e_i-e_j)\le 2q,\quad
 0\le q\le L<1/\sqrt{n(n-1)}.
\]
The slope conditions apply to every pair. Write $s(e)$ for the minimizer. For two admissible errors put $u=e'-e$. An observation graph $G$ specifies the input scale
\[
 \Delta_G=\tfrac12\max_{ij\in E(G)}\|u_i-u_j\|_\infty .
\]
Let $K_G$ be the limit as $\epsilon\downarrow0$ of the supremum of
$\|s(e')-s(e)\|/\Delta_G$ over errors of uniform amplitude at most $\epsilon$ and positive denominator. We set $K_G=\infty$ if arbitrarily small errors can cause a nonzero displacement at zero input scale. Disconnected graphs admit such displacements by offsets constant on each component.

Set $T=\lfloor n^2/4\rfloor$, $\omega=\tfrac12\sqrt{n/T}$, $t=q/\omega$, $h=1-t$ and $U=2\sqrt T/(n\sqrt{n-1})$. Thus $0\le t<U<1$. Write $M(n,t)$ for the minimum number of edges with $K_G=K_{\rm full}$, where full denotes the complete graph.

\begin{theorem}[Computer-assisted]\label{main}
For every admissible pair of slopes,
\[
 \boxed{\displaystyle M(n,t)=\binom n2-\left\lfloor\frac{nk}{2}\right\rfloor},
 \qquad K_{\rm full}=(\omega-q)^{-1}.
\]
For $n\ge12$ the deletion degree is
\[
 k=\left\lfloor n/2+h-\sqrt{nh(1+h)+n^2/4-T}\right\rfloor .
\]
For every order the following finite rule defines $k$. Take the largest $0\le k<\lfloor n/2\rfloor$ such that for every $1\le b\le k$ and $0\le p\le n-1-b$,
\[
 n(h^2+b+pt^2)-(b-h+pt)^2\le T .
\]
All counts in the rule are integers.
\end{theorem}

Since $U=O(n^{-1/2})$, uniformly over the allowed slopes,
\[
 k=n/2-\sqrt{2n}+O(1),\qquad
 M(n,t)=n^2/4+n^{3/2}/\sqrt2+O(n).
\]
Thus half the pairs suffice in the limit. At finite orders the correction is substantial. For example, at order 128 the optimum is 4,992 of 8,128 pairs throughout the range.

\newpage
\hd{From displacements to graph distances}
Let $P$ denote orthogonal projection onto $H$. The map $x\mapsto-Pe(x)$ contracts distances by a factor at most $\sqrt n L<1$. Its unique fixed point equalizes all branches. For any $z\in H$, $\max z_i\ge\|z\|/\sqrt{n(n-1)}$ because the nonnegative numbers $\max z_i-z_j$ have sum $n\max z_i$ and sum of squares $\|z\|^2+n(\max z_i)^2$. Hence the objective increases strictly on every nonzero displacement from the fixed point, which proves uniqueness and identifies $s(e)$.

\begin{lemma}\label{metric}
For connected $G$ with shortest-path distances $d_{ij}$,
\[
 K_G^{-1}=\min_{v\in H,\ \|v\|=1}\max_{i<j}
 \frac{|v_i-v_j|/2-q}{d_{ij}}=:r_G .
\]
\end{lemma}
\begin{proof}
On the unit sphere the smallest half-range is $\omega$. Indeed, for a vector of range at most one, translation puts it in the unit cube. Convexity gives $\max\|Py\|^2=T/n$ at a binary vector split as evenly as possible. This proves the claim by scaling and gives $r_G\ge(\omega-q)/\mathrm{diam}(G)>0$.

Write $z=s(e')-s(e)$. Subtract the branch equalities at the two minimizers. The change of $e_i-e_j$ along $z$ is bounded by $2q\|z\|$. The difference $u_i-u_j$ at the second point telescopes along a shortest path. Consequently
\[
 |z_i-z_j|/2\le q\|z\|+d_{ij}\Delta_G.
\]
Dividing by $\|z\|$ when nonzero gives the upper bound on sensitivity.

For the reverse bound choose a minimizing $v$ and write $r=r_G$. Define
\[
 c_i=\min_j(v_j+q+2r d_{ij}),\qquad p_i=c_i-v_i .
\]
The term $j=i$ and the inequalities defining $r$ give $|p_i|\le q$. The triangle inequality gives $|c_i-c_j|\le2r d_{ij}$. For $\delta>0$ set
\[
 e_i(x)=p_i\min(\delta,\max(0,\langle v,x\rangle)),\qquad
 e'_i(x)=e_i(x)-\delta c_i .
\]
Both systems meet the slope bounds, and their amplitudes tend to zero. The branches equalize at $0$ and $\delta v$, respectively. Since $\Delta_G\le\delta r$, this attains the required ratio.
\end{proof}

For the complete graph this proves the sensitivity in Theorem~\ref{main}. At $q=0$ a change of scale gives
\[
 K_G=2\sqrt{n\,\spred(G)},\qquad
 \spred(\text{complete graph})=T/n^2 .
\]
Indeed the spread is the maximum of $\|Py\|^2/n$ under unit edge differences. Rescale a maximizing potential to unit centered length. Consequently the edge count in Theorem~\ref{main} at $t=0$ answers the graph question in the title. The coordinate slopes may still share a common error function, which cancels in every comparison.

\newpage
\hd{A four-value test for exact preservation}
We use the Lipschitz polytope of a finite metric \cite{gp}. Fixing one value removes translation freedom, as in \cite[Prop.~42]{mve}. Here the off-diagonal metric is $t+h d_{ij}$. We exploit its two possible distances once a degree bound has been proved.

Let $J$ be the graph of omitted pairs. A biclique in $J$ consists of disjoint nonempty sets $A,B$ with all cross edges present. Edges within the sets are unrestricted. Write $a=|A|$, $b=|B|$.
\begin{lemma}\label{four}
Equality with full sensitivity holds exactly when every biclique and every integer $0\le p\le n-a-b$ satisfy
\begin{equation}
 S(t)=n(ah^2+b+pt^2)-(b-ah+pt)^2\le T. \label{test}
\end{equation}
\end{lemma}
\begin{proof}
For connected $G$, consider potentials satisfying
\[
 |y_i-y_j|\le t+h d_{ij}.
\]
By Lemma~\ref{metric}, equality is equivalent to $\max n\|Py\|^2=T$. Indeed $\|2\omega Py\|^2=n\|Py\|^2/T$ and $\omega(t+h d_{ij})=q+(\omega-q)d_{ij}$. A larger value lets us scale $2\omega Py$ down to a unit vector with strict slack at $r=\omega-q$. Conversely strict slack permits expansion beyond unit length. A balanced binary assignment attains $T$.

Assign $-h$ on $A$, $1$ on $B$, $t$ on $p$ other vertices and zero elsewhere. Only cross pairs exceed distance one in value, and their gap is $1+h$. This proves necessity. In particular a star with $b=\lfloor n/2\rfloor$ leaves and $p=0$ gives $T+2bh+(n-1)h^2>T$. Thus the test forces maximum degree in $J$ below $\lfloor n/2\rfloor$. Nonadjacent vertices in $G$ then have a common neighbor, by counting their neighbors. This also rules out every disconnected $G$.

The constraints now reduce to unit edge differences and total range at most $1+h$. Fix a vertex of minimum value at zero and require all values nonnegative. Maximize the convex objective at a vertex of this bounded polytope. If the range bound is slack, each positive coordinate connects to a zero by edges of tight unit difference. Otherwise a component missing all zeros could shift slightly both ways. All values are then integers and the range is at most one, giving the binary bound.

If the range bound is tight, every interior coordinate similarly connects by tight unit differences to an endpoint. The only possible interior values are $1,h$. The two endpoint sets form a biclique of $J$. Translating by $-h$ yields exactly \eqref{test}, including the case $h=1$ when the interior levels coincide.
\end{proof}

For fixed counts, $S$ is convex as a squared norm of an affine vector after centering. At $t=1$ it is a binary score. Thus a passing test continues to pass for larger $t$ up to one. For all bicliques with $2\le a\le b$ it will suffice to enforce
\begin{equation}
 n(a+b)-(a-b)^2\le T. \label{zero}
\end{equation}

\newpage
\hd{The degree bound and its attainment}
Every vertex of degree $b$ in $J$ gives stars of all sizes through $b$. Lemma~\ref{four} thus bounds the degree by the finite rule in Theorem~\ref{main}. Summing degrees bounds the number of omitted pairs by $\lfloor nk/2\rfloor$.

For $a=1,p=0$ the score $nb-b^2+2bh+(n-1)h^2$ increases for $b\le n/2$. Solving the equality gives the root in Theorem~\ref{main}. Let $k_0$ be its floor at $t=0$. For $b\le k_0$ all $p$ pass by convexity. For $b\ge k_0+1$ the increment over $p=0$ is
\[
 pt[(n-2-p)t-2(b-1)]\le0
\]
when $n\ge12$. Indeed $(n-2)U\le2k_0$ follows for orders 12 through 15 from $k_0=2,2,2,3$, and thereafter from $2k_0\ge n-2\sqrt{2n+1/4}\ge\sqrt n$. This proves the closed formula. The cutoff matters. At $n=9$, $b=2$ and $t=7/20$, the score increases from $19.98$ to $20.015$ when $p$ changes from zero to one, crossing $T=20$.

\paragraph{Construction.}
For $n\ge129$ let $K$ be the largest $k$ for $0\le t<U$. On $\mathbb Z/n\mathbb Z$ construct a graph $D$ from differences $\pm1$ and $\lfloor K/2\rfloor$ further opposite pairs, excluding zero and any element of order two. Its degree is $d=2+2\lfloor K/2\rfloor$. We require \eqref{zero} only for $2\le a\le b$ in $D$. For each needed $k$, take $\lfloor k/2\rfloor$ of the further pairs and, for odd $k$, a matching of size $\lfloor n/2\rfloor$ along the unit cycle. The resulting $J$ has exactly $\lfloor nk/2\rfloor$ edges. Its stars pass by definition and other bicliques inherit \eqref{zero}.

\paragraph{A fourteen-vertex construction by hand.}
Here $k$ changes from two to three at $\tau=(16-\sqrt{217})/13$, the smaller root of $52-32t+13t^2=49$. A 14-cycle realizes degree two. For degree three take two copies of $\mathbb Z/7\mathbb Z$ and omit pairs across copies with difference $0,1,3$. Every nonzero residue occurs once as an ordered difference of these three offsets. Thus no two points share two neighbors. Both constructions avoid four-cycles, so only stars need testing. Taking $J$ to be two disjoint copies of $K_4$ and one $K_{3,3}$ gives the same 70 retained pairs and the same degrees as the second design. Its $(2,3)$ biclique gives $69-60t+24t^2>49$ throughout $0\le t<1/\sqrt{13}$.

\newpage
\subsection*{Two designs with the same comparison budget}
Each matrix below shows the \emph{omitted} pairs. A filled cell at row $i$, column $j$ means that $i$ and $j$ are never compared directly. Each row has three filled cells. Each pair occurs twice by symmetry, so both designs omit $14\cdot3/2=21$ pairs and retain 70.
\begin{center}
\setlength{\unitlength}{1pt}
\begin{picture}(410,202)
\put(98,191){\makebox(0,0){\small\bfseries A. Incidence design}}
\put(21,9){{\color{black!30}\linethickness{0.25pt}\line(0,1){154}}}
\put(21,9){{\color{black!30}\linethickness{0.25pt}\line(1,0){154}}}
\put(32,9){{\color{black!30}\linethickness{0.25pt}\line(0,1){154}}}
\put(21,20){{\color{black!30}\linethickness{0.25pt}\line(1,0){154}}}
\put(43,9){{\color{black!30}\linethickness{0.25pt}\line(0,1){154}}}
\put(21,31){{\color{black!30}\linethickness{0.25pt}\line(1,0){154}}}
\put(54,9){{\color{black!30}\linethickness{0.25pt}\line(0,1){154}}}
\put(21,42){{\color{black!30}\linethickness{0.25pt}\line(1,0){154}}}
\put(65,9){{\color{black!30}\linethickness{0.25pt}\line(0,1){154}}}
\put(21,53){{\color{black!30}\linethickness{0.25pt}\line(1,0){154}}}
\put(76,9){{\color{black!30}\linethickness{0.25pt}\line(0,1){154}}}
\put(21,64){{\color{black!30}\linethickness{0.25pt}\line(1,0){154}}}
\put(87,9){{\color{black!30}\linethickness{0.25pt}\line(0,1){154}}}
\put(21,75){{\color{black!30}\linethickness{0.25pt}\line(1,0){154}}}
\put(98,9){{\color{black!30}\linethickness{0.25pt}\line(0,1){154}}}
\put(21,86){{\color{black!30}\linethickness{0.25pt}\line(1,0){154}}}
\put(109,9){{\color{black!30}\linethickness{0.25pt}\line(0,1){154}}}
\put(21,97){{\color{black!30}\linethickness{0.25pt}\line(1,0){154}}}
\put(120,9){{\color{black!30}\linethickness{0.25pt}\line(0,1){154}}}
\put(21,108){{\color{black!30}\linethickness{0.25pt}\line(1,0){154}}}
\put(131,9){{\color{black!30}\linethickness{0.25pt}\line(0,1){154}}}
\put(21,119){{\color{black!30}\linethickness{0.25pt}\line(1,0){154}}}
\put(142,9){{\color{black!30}\linethickness{0.25pt}\line(0,1){154}}}
\put(21,130){{\color{black!30}\linethickness{0.25pt}\line(1,0){154}}}
\put(153,9){{\color{black!30}\linethickness{0.25pt}\line(0,1){154}}}
\put(21,141){{\color{black!30}\linethickness{0.25pt}\line(1,0){154}}}
\put(164,9){{\color{black!30}\linethickness{0.25pt}\line(0,1){154}}}
\put(21,152){{\color{black!30}\linethickness{0.25pt}\line(1,0){154}}}
\put(175,9){{\color{black!30}\linethickness{0.25pt}\line(0,1){154}}}
\put(21,163){{\color{black!30}\linethickness{0.25pt}\line(1,0){154}}}
\put(12,157.5){\makebox(0,0){\scriptsize 1}}
\put(26.5,173){\makebox(0,0){\scriptsize 1}}
\put(100,154){{\color{ink}\rule{7pt}{7pt}}}
\put(111,154){{\color{ink}\rule{7pt}{7pt}}}
\put(133,154){{\color{ink}\rule{7pt}{7pt}}}
\put(12,146.5){\makebox(0,0){\scriptsize 2}}
\put(37.5,173){\makebox(0,0){\scriptsize 2}}
\put(111,143){{\color{ink}\rule{7pt}{7pt}}}
\put(122,143){{\color{ink}\rule{7pt}{7pt}}}
\put(144,143){{\color{ink}\rule{7pt}{7pt}}}
\put(12,135.5){\makebox(0,0){\scriptsize 3}}
\put(48.5,173){\makebox(0,0){\scriptsize 3}}
\put(122,132){{\color{ink}\rule{7pt}{7pt}}}
\put(133,132){{\color{ink}\rule{7pt}{7pt}}}
\put(155,132){{\color{ink}\rule{7pt}{7pt}}}
\put(12,124.5){\makebox(0,0){\scriptsize 4}}
\put(59.5,173){\makebox(0,0){\scriptsize 4}}
\put(133,121){{\color{ink}\rule{7pt}{7pt}}}
\put(144,121){{\color{ink}\rule{7pt}{7pt}}}
\put(166,121){{\color{ink}\rule{7pt}{7pt}}}
\put(12,113.5){\makebox(0,0){\scriptsize 5}}
\put(70.5,173){\makebox(0,0){\scriptsize 5}}
\put(100,110){{\color{ink}\rule{7pt}{7pt}}}
\put(144,110){{\color{ink}\rule{7pt}{7pt}}}
\put(155,110){{\color{ink}\rule{7pt}{7pt}}}
\put(12,102.5){\makebox(0,0){\scriptsize 6}}
\put(81.5,173){\makebox(0,0){\scriptsize 6}}
\put(111,99){{\color{ink}\rule{7pt}{7pt}}}
\put(155,99){{\color{ink}\rule{7pt}{7pt}}}
\put(166,99){{\color{ink}\rule{7pt}{7pt}}}
\put(12,91.5){\makebox(0,0){\scriptsize 7}}
\put(92.5,173){\makebox(0,0){\scriptsize 7}}
\put(100,88){{\color{ink}\rule{7pt}{7pt}}}
\put(122,88){{\color{ink}\rule{7pt}{7pt}}}
\put(166,88){{\color{ink}\rule{7pt}{7pt}}}
\put(12,80.5){\makebox(0,0){\scriptsize 8}}
\put(103.5,173){\makebox(0,0){\scriptsize 8}}
\put(23,77){{\color{ink}\rule{7pt}{7pt}}}
\put(67,77){{\color{ink}\rule{7pt}{7pt}}}
\put(89,77){{\color{ink}\rule{7pt}{7pt}}}
\put(12,69.5){\makebox(0,0){\scriptsize 9}}
\put(114.5,173){\makebox(0,0){\scriptsize 9}}
\put(23,66){{\color{ink}\rule{7pt}{7pt}}}
\put(34,66){{\color{ink}\rule{7pt}{7pt}}}
\put(78,66){{\color{ink}\rule{7pt}{7pt}}}
\put(12,58.5){\makebox(0,0){\scriptsize 10}}
\put(125.5,173){\makebox(0,0){\scriptsize 10}}
\put(34,55){{\color{ink}\rule{7pt}{7pt}}}
\put(45,55){{\color{ink}\rule{7pt}{7pt}}}
\put(89,55){{\color{ink}\rule{7pt}{7pt}}}
\put(12,47.5){\makebox(0,0){\scriptsize 11}}
\put(136.5,173){\makebox(0,0){\scriptsize 11}}
\put(23,44){{\color{ink}\rule{7pt}{7pt}}}
\put(45,44){{\color{ink}\rule{7pt}{7pt}}}
\put(56,44){{\color{ink}\rule{7pt}{7pt}}}
\put(12,36.5){\makebox(0,0){\scriptsize 12}}
\put(147.5,173){\makebox(0,0){\scriptsize 12}}
\put(34,33){{\color{ink}\rule{7pt}{7pt}}}
\put(56,33){{\color{ink}\rule{7pt}{7pt}}}
\put(67,33){{\color{ink}\rule{7pt}{7pt}}}
\put(12,25.5){\makebox(0,0){\scriptsize 13}}
\put(158.5,173){\makebox(0,0){\scriptsize 13}}
\put(45,22){{\color{ink}\rule{7pt}{7pt}}}
\put(67,22){{\color{ink}\rule{7pt}{7pt}}}
\put(78,22){{\color{ink}\rule{7pt}{7pt}}}
\put(12,14.5){\makebox(0,0){\scriptsize 14}}
\put(169.5,173){\makebox(0,0){\scriptsize 14}}
\put(56,11){{\color{ink}\rule{7pt}{7pt}}}
\put(78,11){{\color{ink}\rule{7pt}{7pt}}}
\put(89,11){{\color{ink}\rule{7pt}{7pt}}}
\put(316,191){\makebox(0,0){\small\bfseries B. Clustered design}}
\put(239,9){{\color{black!30}\linethickness{0.25pt}\line(0,1){154}}}
\put(239,9){{\color{black!30}\linethickness{0.25pt}\line(1,0){154}}}
\put(250,9){{\color{black!30}\linethickness{0.25pt}\line(0,1){154}}}
\put(239,20){{\color{black!30}\linethickness{0.25pt}\line(1,0){154}}}
\put(261,9){{\color{black!30}\linethickness{0.25pt}\line(0,1){154}}}
\put(239,31){{\color{black!30}\linethickness{0.25pt}\line(1,0){154}}}
\put(272,9){{\color{black!30}\linethickness{0.25pt}\line(0,1){154}}}
\put(239,42){{\color{black!30}\linethickness{0.25pt}\line(1,0){154}}}
\put(283,9){{\color{black!30}\linethickness{0.25pt}\line(0,1){154}}}
\put(239,53){{\color{black!30}\linethickness{0.25pt}\line(1,0){154}}}
\put(294,9){{\color{black!30}\linethickness{0.25pt}\line(0,1){154}}}
\put(239,64){{\color{black!30}\linethickness{0.25pt}\line(1,0){154}}}
\put(305,9){{\color{black!30}\linethickness{0.25pt}\line(0,1){154}}}
\put(239,75){{\color{black!30}\linethickness{0.25pt}\line(1,0){154}}}
\put(316,9){{\color{black!30}\linethickness{0.25pt}\line(0,1){154}}}
\put(239,86){{\color{black!30}\linethickness{0.25pt}\line(1,0){154}}}
\put(327,9){{\color{black!30}\linethickness{0.25pt}\line(0,1){154}}}
\put(239,97){{\color{black!30}\linethickness{0.25pt}\line(1,0){154}}}
\put(338,9){{\color{black!30}\linethickness{0.25pt}\line(0,1){154}}}
\put(239,108){{\color{black!30}\linethickness{0.25pt}\line(1,0){154}}}
\put(349,9){{\color{black!30}\linethickness{0.25pt}\line(0,1){154}}}
\put(239,119){{\color{black!30}\linethickness{0.25pt}\line(1,0){154}}}
\put(360,9){{\color{black!30}\linethickness{0.25pt}\line(0,1){154}}}
\put(239,130){{\color{black!30}\linethickness{0.25pt}\line(1,0){154}}}
\put(371,9){{\color{black!30}\linethickness{0.25pt}\line(0,1){154}}}
\put(239,141){{\color{black!30}\linethickness{0.25pt}\line(1,0){154}}}
\put(382,9){{\color{black!30}\linethickness{0.25pt}\line(0,1){154}}}
\put(239,152){{\color{black!30}\linethickness{0.25pt}\line(1,0){154}}}
\put(393,9){{\color{black!30}\linethickness{0.25pt}\line(0,1){154}}}
\put(239,163){{\color{black!30}\linethickness{0.25pt}\line(1,0){154}}}
\put(230,157.5){\makebox(0,0){\scriptsize 1}}
\put(244.5,173){\makebox(0,0){\scriptsize 1}}
\put(252,154){{\color{ink}\rule{7pt}{7pt}}}
\put(263,154){{\color{ink}\rule{7pt}{7pt}}}
\put(274,154){{\color{ink}\rule{7pt}{7pt}}}
\put(230,146.5){\makebox(0,0){\scriptsize 2}}
\put(255.5,173){\makebox(0,0){\scriptsize 2}}
\put(241,143){{\color{ink}\rule{7pt}{7pt}}}
\put(263,143){{\color{ink}\rule{7pt}{7pt}}}
\put(274,143){{\color{ink}\rule{7pt}{7pt}}}
\put(230,135.5){\makebox(0,0){\scriptsize 3}}
\put(266.5,173){\makebox(0,0){\scriptsize 3}}
\put(241,132){{\color{ink}\rule{7pt}{7pt}}}
\put(252,132){{\color{ink}\rule{7pt}{7pt}}}
\put(274,132){{\color{ink}\rule{7pt}{7pt}}}
\put(230,124.5){\makebox(0,0){\scriptsize 4}}
\put(277.5,173){\makebox(0,0){\scriptsize 4}}
\put(241,121){{\color{ink}\rule{7pt}{7pt}}}
\put(252,121){{\color{ink}\rule{7pt}{7pt}}}
\put(263,121){{\color{ink}\rule{7pt}{7pt}}}
\put(230,113.5){\makebox(0,0){\scriptsize 5}}
\put(288.5,173){\makebox(0,0){\scriptsize 5}}
\put(296,110){{\color{ink}\rule{7pt}{7pt}}}
\put(307,110){{\color{ink}\rule{7pt}{7pt}}}
\put(318,110){{\color{ink}\rule{7pt}{7pt}}}
\put(230,102.5){\makebox(0,0){\scriptsize 6}}
\put(299.5,173){\makebox(0,0){\scriptsize 6}}
\put(285,99){{\color{ink}\rule{7pt}{7pt}}}
\put(307,99){{\color{ink}\rule{7pt}{7pt}}}
\put(318,99){{\color{ink}\rule{7pt}{7pt}}}
\put(230,91.5){\makebox(0,0){\scriptsize 7}}
\put(310.5,173){\makebox(0,0){\scriptsize 7}}
\put(285,88){{\color{ink}\rule{7pt}{7pt}}}
\put(296,88){{\color{ink}\rule{7pt}{7pt}}}
\put(318,88){{\color{ink}\rule{7pt}{7pt}}}
\put(230,80.5){\makebox(0,0){\scriptsize 8}}
\put(321.5,173){\makebox(0,0){\scriptsize 8}}
\put(285,77){{\color{ink}\rule{7pt}{7pt}}}
\put(296,77){{\color{ink}\rule{7pt}{7pt}}}
\put(307,77){{\color{ink}\rule{7pt}{7pt}}}
\put(230,69.5){\makebox(0,0){\scriptsize 9}}
\put(332.5,173){\makebox(0,0){\scriptsize 9}}
\put(362,66){{\color{ink}\rule{7pt}{7pt}}}
\put(373,66){{\color{ink}\rule{7pt}{7pt}}}
\put(384,66){{\color{ink}\rule{7pt}{7pt}}}
\put(230,58.5){\makebox(0,0){\scriptsize 10}}
\put(343.5,173){\makebox(0,0){\scriptsize 10}}
\put(362,55){{\color{ink}\rule{7pt}{7pt}}}
\put(373,55){{\color{ink}\rule{7pt}{7pt}}}
\put(384,55){{\color{ink}\rule{7pt}{7pt}}}
\put(230,47.5){\makebox(0,0){\scriptsize 11}}
\put(354.5,173){\makebox(0,0){\scriptsize 11}}
\put(362,44){{\color{ink}\rule{7pt}{7pt}}}
\put(373,44){{\color{ink}\rule{7pt}{7pt}}}
\put(384,44){{\color{ink}\rule{7pt}{7pt}}}
\put(230,36.5){\makebox(0,0){\scriptsize 12}}
\put(365.5,173){\makebox(0,0){\scriptsize 12}}
\put(329,33){{\color{ink}\rule{7pt}{7pt}}}
\put(340,33){{\color{ink}\rule{7pt}{7pt}}}
\put(351,33){{\color{ink}\rule{7pt}{7pt}}}
\put(230,25.5){\makebox(0,0){\scriptsize 13}}
\put(376.5,173){\makebox(0,0){\scriptsize 13}}
\put(329,22){{\color{ink}\rule{7pt}{7pt}}}
\put(340,22){{\color{ink}\rule{7pt}{7pt}}}
\put(351,22){{\color{ink}\rule{7pt}{7pt}}}
\put(230,14.5){\makebox(0,0){\scriptsize 14}}
\put(387.5,173){\makebox(0,0){\scriptsize 14}}
\put(329,11){{\color{ink}\rule{7pt}{7pt}}}
\put(340,11){{\color{ink}\rule{7pt}{7pt}}}
\put(351,11){{\color{ink}\rule{7pt}{7pt}}}
\put(360,53){{\linethickness{1.6pt}\framebox(33,22){}}}
\end{picture}
\end{center}
\noindent\textbf{Figure 1.} In A, any two rows share at most one filled column. In B, rows 9 and 10 share columns 12, 13 and 14 (outlined). The rectangle witnesses failure of the full sensitivity bound.

\paragraph{Reading the obstruction.}
For design A compare rows in the first block of seven. Their filled columns are translates of $\{0,1,3\}$ in the other block, with indices taken modulo seven. The six nonzero ordered differences occur once each. The same argument works for the last seven rows, and rows from opposite blocks have disjoint supports. There is no filled two-by-two rectangle. The star test alone determines when this design works.

For design B take the two outlined rows as $A$ and the three outlined columns as $B$. Give the rows value $-h$, the columns value 1 and all other vertices value zero. Only the six omitted pairs between these groups have a gap exceeding one. The resulting score is
\[
 14(2h^2+3)-(3-2h)^2=69-60t+24t^2.
\]
It exceeds 49 even at $t=1/3$, beyond the admissible interval. Thus equality fails for every allowed slope.

\paragraph{Design implication.}
At $t=1/7$, design A is optimal and design B fails. Checking the comparison count and every individual degree would leave the two designs indistinguishable. The common neighborhoods distinguish them immediately.

\newpage
\hd{A spectral certificate}
Let $c$ be the largest number of common neighbors of two distinct vertices of the $d$-regular graph $D$, put $C=c/n$, and let $\lambda$ be the operator norm of its adjacency matrix on the zero-sum space. A biclique with $2\le a\le b$ has $b\le c$. For $C<1/8$ this already implies \eqref{zero} by integrality.

\begin{lemma}\label{spectral}
If $1/8\le C<1/2$, condition \eqref{zero} holds for every such biclique provided
\begin{equation}
 \frac{\lambda}{n-d}<\frac{g}{\sqrt{2+4g+g^2}},
 \qquad g=\sqrt{2C}-2C. \label{spect}
\end{equation}
\end{lemma}
\begin{proof}
Put $\alpha=a/n,\ \beta=b/n,\ s=\alpha+\beta,\ P_*=\alpha\beta$. Applying the adjacency matrix between the centered indicators of the two sets yields
\[
 (n-d)ab/n\le\lambda\sqrt{ab(1-\alpha)(1-\beta)}.
\]
Hence $\lambda/(n-d)\ge\sqrt{P_* /(1-s+P_*)}$. A violation of \eqref{zero} implies $4P_*>(1/2-s)^2$, since the left side of \eqref{zero} is integral.

Set $s_0=1/2-g$. For $s\le s_0$ the lower bound on the ratio is at least
\[
 \frac{1/2-s}{\sqrt{4(1-s)+(1/2-s)^2}}.
\]
This decreases to the right side of \eqref{spect} at $s_0$. For $s\ge s_0$, the bounds $\alpha\le\beta\le C$ imply $P_*\ge C(s-C)$, since $(C-\alpha)(C-\beta)\ge0$. Here $s_0\ge C$. Substituting this product into the ratio bound gives an increasing function of $s$, with the same value at $s_0$ because $C(s_0-C)=g^2/4$. Either case contradicts \eqref{spect}.
\end{proof}

In particular $C\le1/3$, $d\le n/2$ and $\lambda\le0.046n$ suffice. On $[1/8,1/3]$ the quantity $g$ decreases, and at $1/3$ the right side of \eqref{spect} still exceeds $0.092$.

\paragraph{Why two statistics?}
A bound on common neighbors controls the larger side when the smaller side has at least two vertices. A bound on the spectrum controls the product of the sizes. Combining them at $s_0$ excludes rectangles that either statistic alone might allow. The closest finite certificate occurs at $n=843$, where the ratio of the two sides of \eqref{spect} is approximately $0.999639$. Section 8 specifies the integer comparison used at this margin.

\newpage
\hd{Existence for every order at least 4096}
Choose $r=\lfloor K/2\rfloor$ further pairs uniformly without replacement from the $m$ eligible pairs. Since $h>0.98$, the formula gives $K\le n/2+1-\sqrt n$, hence $d\le n/2$ and $r\le m/2$. We bound two failure probabilities under this same uniform law.

\paragraph{Common neighbors.}
Fix $0,u$ with $u\ne0$. First include each eligible pair independently with probability $1/2$. The count selected is at least $r$ with probability at least half. Conditional on the count, we have a uniform subset. Monotonicity by ordered sampling thus bounds the fixed-size failure probability by twice the independent one.

At most four candidate neighbors $z$ use a forced difference $z$ or $z-u$ equal to $\pm1$. At most two solve $2z=u$. Apart from these exceptions, the indicators are zero or products of two distinct bits, with mean at most $1/4$. A bit occurs in at most four indicators, as each of $z,z-u$ can equal either sign. Their sum $X$ satisfies the read-four bound (see also \cite{read})
\[
 \Pr(X-\E X\ge x)\le \exp(-x^2/(2n)).
\]
Indeed, for nonnegative factors with this incidence restriction, integrating one bit at a time by H\"older gives $\E\prod f_i\le\prod(\E f_i^4)^{1/4}$. Apply this to exponentials of the centered indicators with parameter $\theta$. Hoeffding's lemma bounds the log moment by $n\theta^2/2$. Take $\theta=x/n$. Since $n/3-6-n/4\ge0.081n$, translation and the union bound give a failure probability at most $2n\exp(-0.081^2 n/2)$.

\paragraph{Spectrum.}
Now select independently with probability $r/m$ and condition on exactly $r$ selections. The binomial mode is $r$. Chebyshev's inequality places at least $3/4$ of the mass within $\sqrt m$ of $r$, so conditioning costs a factor at most $4\sqrt n$.

At frequency $j\ne0$ the eigenvalue is the sum of $2\cos(2\pi ij/n)$ over chosen representatives $i$, including the forced pair. Its unconditioned mean has absolute value at most four by character orthogonality, since the excluded residues contribute at most four before multiplication by $r/m$. The random coefficients have sum of squares at most $n$ by the double-angle identity, except when $2j=0$ modulo $n$, where $2n$ suffices. Since $0.046n-4\ge0.045n$, Hoeffding's inequality and conditioning bound spectral failure by
\[
 8\sqrt n\big[n\exp(-2\cdot0.045^2 n)+\exp(-0.045^2 n)\big].
\]
At 4096 the two failure bounds are below $0.012$ and $0.259$, respectively. Every term decreases thereafter. Their sum is below one, establishing existence.

\newpage
\hd{Finite certificates and verification}
The accompanying archive provides explicit graphs, a verifier and a reference log. The proof uses the certificates below 4096. Finding them again is unnecessary.

\begin{center}
\begin{tabular}{@{}lrl@{}}
\toprule
Orders & Graphs & Verification method\\
\midrule
3--128 & 232 & Individual deletion graphs $J$\\
129--228 & 100 & Direct tests on circulants $D$\\
229--4095 & 3,867 & Integer spectral bounds on $D$\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Degrees.}
The star test minus $T$ has form $A-2Bt+Et^2$ with $B>0$ and $E\ge0$. If $A>0$, passage before the open endpoint $U$ is equivalent to $(A+EU^2)^2<4B^2U^2$. This follows from convexity and passage at one. All terms are rational. For small orders the checks cover every integer between the endpoint degrees, including both extremes. For the larger orders only the maximum is needed to build $D$.

\paragraph{Direct checks.}
For a fixed smaller side, intersect the neighborhoods of its members. The largest possible opposite side has the size $b$ of this intersection. The score in \eqref{zero} increases with $b$ up to $n/2$. Stop when $b<a$ or when $2nb\le T$, since both sides of every later relevant test then have size at most $b$. For circulants translate one member to zero. The small-order verifier also checks degree and edge counts.

\paragraph{Spectral checks.}
Set $B_0=10^{15}$. The verifier computes an upper bound $L_0$ for $B_0\lambda$ and uses $G_0=\lfloor B_0\sqrt{2cn}\rfloor-2cB_0$. It checks
\[
 L_0^2\big[2(nB_0)^2+4nB_0G_0+G_0^2\big]
 < ((n-d)B_0G_0)^2 .
\]
Rounding down is safe because the right side of \eqref{spect} increases with $g$. To bound $2\cos$, fold angles to $[0,\pi/2]$ with the correct sign. Using $\lfloor B_0\pi\rfloor=3141592653589793$ gives angle error below $2/B_0$ and squared-angle error below $8/B_0$ after truncation. The absolute Taylor terms through degree 22 have error at most $12/B_0$ each. Indeed true terms are at most two, the recurrence multiplier after the first step is at most $2.5/12$, and each step adds at most $9/B_0$. The remainder is below $1.571^{24}/24!<1/B_0$. Adding $1000/B_0$ per opposite pair covers these errors. Products use signed 128-bit arithmetic, sums fit in signed 64 bits. This completes the finite part of Theorem~\ref{main}.

\newpage
\hd{When the optimal count changes}
For $n\ge12$, each transition to a new degree $b$ occurs at the smaller root of
\[
 n(1+b)-(b-1)^2-T-2(n-1+b)t+(n-1)t^2=0 .
\]
The larger deletion degree applies at equality. The following values for $n=781$ illustrate the first order with two transitions, as certified by the endpoint counts through that order (Section 10). We write $t_b$ for the root above.

\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
Slope range & $k$ & Omitted & Retained\\
\midrule
$0\le t<t_{352}$ &351&137,065&167,525\\
$t_{352}\le t<t_{353}$ &352&137,456&167,134\\
$t_{353}\le t<U$ &353&137,846&166,744\\
\bottomrule
\end{tabular}
\end{center}
Here $t_{352}\approx0.00088366$, $t_{353}\approx0.03574429$ and $U\approx0.03580571$. For a fixed $L$, the final regime is accessible only if $L\ge\omega t_{353}$.

\paragraph{At most two drops.}
Let $f$ denote the expression inside the floor for $n\ge12$ and $\delta=n^2/4-T$. Since $h>2/3$ and $0\le\delta\le1/4$,
\[
 0<f'(t)=-1+\frac{n(1+2h)}{2\sqrt{nh(1+h)+\delta}}
 <\sqrt n\sqrt{1+\frac{1}{4h(1+h)}}<1.11\sqrt n.
\]
Here positivity follows by squaring, since $n^2(1+2h)^2-4nh(1+h)-4\delta>0$. Thus $f(U)-f(0)<1.11\sqrt{n/(n-1)}<2$. At most two integer thresholds can be crossed. For orders 3 through 11, the endpoint checks give at most one drop. Each degree step strictly increases $\lfloor nk/2\rfloor$.

\paragraph{Infinitely many examples.}
Let $n=2m^2+2$ for positive integers $m$ and denote the expression inside the floor by $f(t)$. Then
\[
 f(0)=n/2+1-2m-\frac{4}{\sqrt{4m^2+4}+2m}.
\]
As $m$ grows, $f(0)$ approaches an integer from below in the sense that the displayed correction tends to zero. Here $U=1/\sqrt{n-1}$, and
\[
 f(U)-f(0)=-U+\frac{\sqrt n\,U(3-U)}
 {\sqrt2+\sqrt{(1-U)(2-U)}}\ \longrightarrow\ \frac{3}{2\sqrt2}.
\]
The limit lies strictly between one and two. Since $f$ increases strictly on this interval for large $m$ by differentiation, two integers are crossed before $U$ for every sufficiently large $m$.

\paragraph{Interpretation.}
The reference sensitivity increases with $q$. A reduction in the number of comparisons means that fewer pairs attain this changing reference. It implies no improvement in absolute accuracy. Extending the count to unequal branch weights or to measurements available at only finitely many locations remains open here.

\newpage
\hd{Reproduction and scope}
\paragraph{Verification and disclosure.}
Run \texttt{sh check.sh} from the supplement root with Python 3.10+ and GNU C++17 on a 64-bit system. Generative AI played the primary role in deriving the results, drafting the paper and developing the verification code. The author has reviewed and understood parts of the work. Independent verification is pending.

\paragraph{What the certificate checks.}
Below order 129 the verifier checks each omitted graph. From 129 through 4095 it recomputes the extreme degrees and verifies one template per order.

\paragraph{Second check on the first two-step example.}
For a star with $b$ leaves put $m=n-1-b$. After translation the levels $0,2-t,1,1-t$ have multiplicities $1,b,p,m-p$. Summing squared gaps over unordered pairs gives
\[
 b(2-t)^2+p+(m-p)(1-t)^2+bp(1-t)^2+b(m-p)+p(m-p)t^2.
\]
The script \texttt{transitions.py} scans the stars directly, without the closed degree formula. A passing score at zero covers every $t$ by convexity. Otherwise it checks each required $p$ at the open upper endpoint by integer comparison. It stops at the first failing star. For orders 3 through 4095 the numbers of orders with zero, one and two drops are 25, 3967 and 101. The first two-step order is 781. The second threshold lies strictly between $0.03574429$ and $0.03574430$, below $U$.

\paragraph{Numerical margin.}
For order 843, the template has degree 384 and maximum common neighborhood 207. The integer test uses $L_0=56\,665\,879\,514\,003\,762$ at scale $10^{15}$. The ratio of the two sides of (3) is below $0.99964$. Rounding to three decimal places would obscure the strict inequality. The verification script uses no floating-point decisions for this test.

\paragraph{Scope of the claim.}
The checks certify the finite witnesses. The reductions and the existence proof for large orders rely on the arguments above.

\end{document}